\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{21,70,112}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Fractional charge and gapped exchange of two Laughlin quasiholes on the sphere},pdfauthor={Xuyang Peng}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathcal F}
\newcommand{\CD}{\mathcal C}
\newcommand{\A}{\mathcal A}
\newcommand{\Res}{\mathcal R}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ab}{\mathrm{AB}}
\newcommand{\stat}{\mathrm{ex}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\rapid}[1]{O_M\big((1+#1)^{-M}\big)}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\im}{Im}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Fractional charge and gapped exchange of two\\ Laughlin quasiholes on the sphere}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove a uniform spectral gap along the exchange of two point-pinned
quasiholes in the fermionic spherical $V_1$ model at filling $1/3$.
With $N$ electrons and $3N-1$ flux quanta, the gap is bounded below whenever
the separation $L$ exceeds a fixed threshold in magnetic lengths.
In a disk about either pin of radius $r\le L/3$, the missing particle
number tends to $1/3$ as $r\to\infty$ with $r/R\to0$, where $R$ is the
sphere radius. After subtraction of the Aharonov--Bohm phase, the Berry
phase of a positive exchange along opposite semicircles tends to
$\pi/3$ as the separation diverges and its ratio to the sphere radius
vanishes. We give finite-size estimates for both observables and for
adiabatic evolution. Starting from the unpinned Fock-space gap, we isolate
a low spectral cluster of the two point potentials compressed to the
zero modes and compute its rank at antipodal pins. Locality then resolves
the density into two radial defects. A dilation identity fixes their mass,
which also determines the statistical part of the Berry connection.
\end{abstract}

\section{Introduction}

What happens if two zeros of a Laughlin wave function are held in place by
repulsive point potentials and the potentials are exchanged? There are two
distinct issues even when the instantaneous ground vector is known exactly.
The motion might excite other states arbitrarily close in energy, and the
phase of the normalized vector depends on the response of all the electrons
to the moving zeros. We control both effects in Haldane's spherical model
\cite{Haldane}. The result gives a microscopic realization of the fractional
charge and statistics predicted for the Laughlin liquid
\cite{Laughlin,ASW}.

\subsection{Hamiltonian and observables}

We set the magnetic length and $\hbar$ equal to one. On the round sphere
with $Q$ flux quanta let $d$ be geodesic distance and $\dd A$ area measure.
Throughout the two-quasihole problem,
\[
 Q=3(N-1)+2=3N-1,\qquad R=\sqrt{Q/2},\qquad A=4\pi R^2=2\pi Q .
\]
Here $R$ and $A$ are the radius and area. The lowest Landau level $U_Q$
consists of homogeneous holomorphic polynomials of degree $Q$ in
$s=(u,v)$. Its invariant scalar product, linear in the second argument,
makes $e_j=\binom Qj^{1/2}u^{Q-j}v^j$, $0\le j\le Q$, orthonormal.
Represent $x$ by a unit spinor $s_x$ up to phase. Write $f_x$ for the
evaluation vector, so $\ip{f_x}{p}=p(s_x)$ and $\norm{f_x}=1$. On
$\F_Q=\bigoplus_n\bigwedge^n U_Q$ write $c(f)$ for annihilation in
orbital $f$ and $n_x=c(f_x)^*c(f_x)$. The identity
\[
 \frac{Q+1}{A}\int |f_x\rangle\langle f_x|\,\dd A_x=I_{U_Q}
\]
follows by rotation invariance and trace. Thus $n_x$ is an orthogonal
projection and represents a repulsive point potential of strength
$A/(Q+1)$ projected to the lowest level.

Let $H_Q$ be the direct sum over particle numbers of the sums of pair
projectors $P_{ij}^{(1)}$ onto spin $Q-1$, with coefficient one per
unordered pair. Our Hamiltonian on $\bigwedge^N U_Q$ is
\begin{equation}\label{eq:model}
 H(a,b)=H_Q+n_a+n_b .
\end{equation}
Put $[s,t]=s_0t_1-s_1t_0$. For $a\ne b$ define the line generated by
\begin{equation}\label{eq:poly}
 \Phi_{a,b}(s_1,\ldots,s_N)=
 \prod_{i<j}[s_i,s_j]^3\prod_i[s_a,s_i][s_b,s_i].
\end{equation}
For a unit vector $\Psi$ on this line, let
$\rho_{a,b}(x)=(Q+1)\ip{\Psi}{n_x\Psi}/A$ be its particle density.
The deficit is measured relative to the flat bulk density $1/(6\pi)$.
For electrons of charge $-e$ a positive deficit $m$ represents charge $+em$.

For the exchange we use $z=v/u$ and also denote the coordinates of the
pins by $a,b$. A positive exchange at separation $L\le\pi R/2$ is
\begin{equation}\label{eq:exchange}
 a=h e^{\ii\theta},\qquad b=-h e^{\ii\theta},\qquad
 h=\tan\frac{L}{4R},\qquad 0\le\theta\le\pi .
\end{equation}
This path is closed for the unordered pair. We use the Berry form
$\ii\ip{\Psi}{\dd\Psi}$ in a returning gauge. The Aharonov--Bohm phase
$\gamma_{\ab}$ for charge $+e/3$ in this convention is minus one third
of the oriented area enclosed by the combined circle.

\begin{theorem}\label{thm:main}
There are $N_0,D,g>0$ such that for $N\ge N_0$ and $L=d(a,b)\ge D$
the following assertions hold.
\begin{enumerate}
\item The ground space of \eqref{eq:model} is the zero-energy line
\eqref{eq:poly}. The rest of the spectrum lies in $[g,\infty)$.
\item For $p=a,b$ and $1\le r\le L/3$,
\begin{equation}\label{eq:charge}
 \int_{d(x,p)\le r}\left(\frac1{6\pi}-\rho_{a,b}(x)\right)\dd A_x
 =\frac13+O\left(\frac{1+r^2}{Q}\right)+\rapid{r}.
\end{equation}
\item For \eqref{eq:exchange} the Berry phase satisfies, modulo $2\pi$,
\begin{equation}\label{eq:phase}
 \gamma_{\stat}-\gamma_{\ab}
 =\frac{\pi}{3}-\frac{4\pi}{3}\frac{h^2}{1+h^2}
   +O(Q^{-1})+\rapid{L},
 \qquad
 \gamma_{\ab}=-\frac{2\pi Q}{3}\frac{h^2}{1+h^2}.
\end{equation}
In particular the difference tends to $\pi/3$ when
$L\to\infty$ and $L/R\to0$. Schr\"odinger evolution in time
$\mathcal T$ with $\theta=\pi t/\mathcal T$, starting from a unit ground
vector $\Psi_0$, ends within $C(1+L)^2/\mathcal T$ in norm of
$e^{\ii\gamma_{\stat}}\Psi_0$.
\end{enumerate}
The bounds hold for every fixed $M>0$, uniformly in the volume and the
allowed positions and radii.
\end{theorem}

The second term on the right of \eqref{eq:phase} retains the curvature
contribution at macroscopic separations. Section~\ref{sec:phase} gives the
connection for more general exchanges. In particular, the locally flat
limit depends only on the braid for paths of length comparable to their
minimum separation in a patch of comparable diameter.

\subsection{Prior work and proof strategy}

Arovas, Schrieffer and Wilczek \cite{ASW} related the Berry phase to the
density enclosed by a quasihole orbit. Einarsson, Sondhi, Girvin and
Arovas \cite{ESGA} analyzed the curvature contribution on the sphere
for a single quasihole. Can, Laskin and Wiegmann
\cite[Appendix E]{CLW} derive the flux, curvature and mutual statistics
terms for transport around a loop from the leading terms of a cumulant
expansion. Trung, Wang and Yang \cite{TWY} relate a full winding to
quasihole spins and compute finite-size Berry phases for two Laughlin
quasiholes on the sphere. Zhao et al.\ \cite{Zhao} study the motion
of one quasihole in a three-electron realization of the spherical model.

For a uniform estimate along a single exchange we need quantitative
control of the density in the presence of both zeros. The plasma
analogy suggests the needed screening. A related problem for dynamical
tracers was studied by Lundholm and Rougerie \cite{LR} and by Lambert,
Lundholm and Rougerie \cite[Theorem 1.1 and Conjecture 1.2]{LLR}.
Their fractional-statistics conjecture concerns tracer kinetic energies.
Here the pins are external parameters.

Dupont and Klevtsov \cite[Sections 3--4]{DK} compute Chern classes on
quasihole configuration spaces and identify the contributions expected
from charge and statistics. Eum \cite{Eum} computes conformal-block
monodromies and studies the physical metric under flux variation on
the Jacobian. For an exchange of positions on the sphere we need the
logarithmic derivative of the physical norm along the path. Indeed,
\eqref{eq:poly} has a single-valued symmetric representative in the
chart, so the whole phase comes from the connection.

Our spectral input is the Fock-space inequality of OpenAI
\cite[Theorem 1.1]{Gap}. See also Gao \cite{Gao} and Scheer and
Khalaf \cite{SK} for bounds on the unpinned gap. The scalar-disorder
theorem of \cite{Stability} treats weak bounded potentials at flux
$3(N-1)$. At our flux the unpinned zero modes are degenerate.
OpenAI \cite[Lemmas 4.1 and 5.2]{Stability} proved the gap of a single
occupation compressed to these modes and constructed local representatives
by time filtering. We extend the comparison of
annihilation operators there to two opposite endpoints simultaneously
and include the finite penalties in \eqref{eq:model}.

Goel \cite[Theorem 1.3]{Goel} obtains fractional charge for $k$ fluxes
inserted at a common pole. In the planar limit his disk excess tends to
$-k/3$, also for states transported by weak disorder. His Open
Question 7.1 asks about braiding separated pins in the presence of
disorder. Here we work in the clean model and resolve the two individual
deficits at finite volume, uniformly along a gapped exchange. Our
calculation of their mass uses the same two-pin state as the phase
calculation.

The key spectral step is to compress the two penalties to the unpinned
zero modes. Each compression is gapped above its kernel. Filtering
the unpinned evolution shows that they nearly commute, which isolates
a low spectral cluster of their sum. Its rank is constant as the pins
move apart and can be evaluated at opposite poles. This proves the gap
in Section~\ref{sec:gap}. We then use local response under pin motion
to show that the density consists of two nearly independent radial
defects against a common background. Their mass is initially unknown.
A Cauchy kernel measures the remote defect exactly up to a rapidly
decaying error. When the pins subtend a right angle, the same derivative
can be computed by dilating the electron coordinates. Comparing the two
determines the mass and thus the exchange phase.

\section{Pinning at the poles}\label{sec:poles}

We first identify the kernel and prove a gap at configurations with an
axis of symmetry. For any flux $q$ we use the same notation $H_q$ as
in Section 1. The only external spectral estimate needed below is
\begin{equation}\label{eq:Fock}
 H_q^2\ge\gamma H_q\quad\text{on }\F_q,\qquad \gamma=1/25,
 \qquad q\ge q_0 .
\end{equation}
In \cite[Theorem 1.1]{Gap} this holds for every fixed positive $\gamma$
below $4616733319001/10^{14}$ with a corresponding flux threshold.
The normalization there is one per pair as in \eqref{eq:model}.
We use \eqref{eq:Fock} at $Q,Q-1,Q-2$ and take $Q\ge q_0+2$.

\begin{lemma}\label{lem:kernel}
For distinct pins the kernel in the $N$-electron sector is precisely
the line \eqref{eq:poly}.
\end{lemma}
\begin{proof}
In $\bigwedge^2 U_Q$ the polynomials divisible by $[s_1,s_2]^3$
are obtained by multiplying symmetric polynomials of bidegree
$(Q-3,Q-3)$ by this cube. The image has highest spin at most $Q-3$
and codimension
$\binom{Q+1}{2}-\binom{Q-1}{2}=2Q-1$.
Its orthogonal complement is exactly the spin $Q-1$ summand, generated
from $e_0\wedge e_1$. Apply this argument to each pair with the remaining
variables fixed. Annihilation by $c(f_a)$ means vanishing upon setting an
electron spinor equal to $s_a$, hence divisibility by $[s_a,s_i]$ for each
$i$. The same holds at $b$. The distinct irreducible factors divide
simultaneously with their required multiplicities. They exhaust degree
$Q$ in every electron, and their product satisfies all the constraints.
\end{proof}

\begin{lemma}[Pole gap]\label{lem:poles}
For one pin or two antipodal pins, $H_Q+\sum_x n_x$ has a uniform
positive lower bound off its kernel in every particle sector.
\end{lemma}

\begin{proof}
Rotate the pins to the poles. Let $\alpha,\delta\in\{0,1\}$ indicate
whether orbitals $0,Q$ respectively are forbidden by the pins.
Write $T=Q-\alpha-\delta$. Let $P_0$ project onto the subspace where
the forbidden orbitals are empty. Identify $\ran P_0$ with $\F_T$ by
mapping orbital $i$ to $i+\alpha$. We first impose emptiness exactly
and then estimate the cost of allowing occupations.

\smallskip\noindent
\emph{Pair rows on the shorter list.}
Writing $c_j=c(e_j)$ at the indicated flux, we have
\begin{equation}\label{eq:rows}
 H_q=\sum_{k=1}^{2q-1}B_{q,k}^* B_{q,k},\qquad
 B_{q,k}=\sum_{\substack{i<j\\i+j=k}} A_{q,k}(i,j)c_jc_i,\qquad
 A_{q,k}(i,j)\propto(j-i)\sqrt{\binom qi\binom qj}.
\end{equation}
The entries are positive and have squared sum one in each row. Indeed,
successive total lowering from $e_0\wedge e_1$ gives these pair vectors.
The one-particle lowering coefficient is $\sqrt{(i+1)(q-i)}$.
After factoring out the new binomial weights, the recursion uses
$i(j-i+1)+j(j-i-1)=(i+j-1)(j-i)$. The row squares give the
second quantization of the orthogonal projector onto their span.

Delete entries meeting a forbidden orbital. The nonempty rows are
$\ell=k+2\alpha$, $1\le k\le 2T-1$. Each retains at least a quarter
of its squared coefficient norm. For $\ell\le Q$ the only possible
deletion is $(0,\ell)$. If this occurs in a nonempty row, $\ell\ge3$
and $(1,\ell-1)$ survives. The ratio of its squared coefficient to the
deleted one is
\[
 \frac{(\ell-2)^2}{\ell^2}\frac{Q\ell}{Q-\ell+1}\ge\frac13 .
\]
Reflection proves the assertion for $\ell>Q$.

For a real function $f$ on $\{0,\ldots,T\}$ let $\CD(f)$ be the
column of annihilators formed from the rows at flux $T$ by multiplying
$A_{T,k}(i,j)$ by $\exp(-f(i)-f(j))$ and normalizing the coefficient
vector of each row again. The shortened rows after normalization give
$\CD(g_0)$ with
\[
 g_0(i)=\tfrac12\big(\alpha\log(i+1)+\delta\log(T-i+1)\big).
\]
Indeed the quotient $\binom Q{i+\alpha}/\binom Ti$ is proportional
to $(i+1)^{-\alpha}(T-i+1)^{-\delta}$. Before normalization the change
of rows is conjugation by
$S(f)=\exp(\sum_{i=0}^T f(i)c_i^*c_i)$.
In particular $\ker\CD(f)=S(f)\ker\CD(0)$.

\smallskip\noindent
\emph{Smoothing the endpoint weights.}
We adapt the one-end estimates of \cite[Lemmas 4.1 and 5.2]{Stability}
to the two ends. Comparing columns before squaring avoids any factor of the
particle number. For $B\ge2$ replace each logarithm by $\ell_B(x)$
equal to $\log B$ for $x\le B$ and $\log x$ for $x\ge2B$, interpolating
by a smooth cutoff in $x/B$. Then
\[
 |\ell_B''(x)|\le C(B+x)^{-2},\qquad
 |\ell_B(x)-\log(B+x)|\le C\qquad(x\ge1).
\]
Call the new weight $\bar g$. We prove
\begin{equation}\label{eq:smooth}
 \norm{\CD(\bar g)-\CD(0)}^2
 \le C\sum_{k=1}^{2T-1}\frac{t_k^{5/2}}{(B+t_k)^4}
 \le C' B^{-1/2},\qquad t_k=\min(k,2T-k).
\end{equation}

Fix $k$, put $t=t_k$, $m=k/2$ and $z=|i-m|/\sqrt t$. All fixed
moments of $1+z$ under the weights $A_{T,k}^2$ are uniformly bounded.
To see this, first allow both orders and omit $(j-i)^2$. The resulting
law of $i$ is hypergeometric with probabilities
$\binom Ti\binom T{k-i}/\binom{2T}k$. Complementing the sample if
necessary reduces the sample size to $t$. The martingale of the final
success count as the sample is exposed has increments bounded by one,
so $z$ has a uniform sub-Gaussian tail. Moreover
$\mathbb E(j-i)^2=k(2T-k)/(2T-1)\asymp t$.
Weighting by $(j-i)^2=4tz^2$ and restricting to one ordering thus
preserves the asserted bounds.

The normalization permits a common factor in each row. Set
$D_{ij}=\exp(2\bar g(m)-\bar g(i)-\bar g(j))$. For a fixed $K$,
\begin{equation}\label{eq:mult}
 |D_{ij}-1|\le C\,\frac{t}{(B+t)^2}(1+z)^K .
\end{equation}
For $|i-m|\le(B+t)/8$ the two endpoint distances of $m$ are at
least $t/2$. Taylor expansion at $m$ cancels the linear terms and
bounds the absolute exponent by $C|i-m|^2/(B+t)^2$, which is bounded
by a constant. In the complementary range $|i-m|\le t/2$ gives
$B\le 4t$ and $z\ge\sqrt t/8$. The arguments of each smoothed
logarithm differ by at most $t$, so the exponential of their difference
is bounded by a fixed power of $1+t$ times a constant. Enlarging $K$
gives \eqref{eq:mult} there as well.

The norm of the coefficient vector after multiplication by $D_{ij}$
differs from one by at most $Ct/(B+t)^2$, by the moment bounds.
For large $B$ it is at least $1/2$. Thus \eqref{eq:mult} still holds
for the normalized multiplier with a changed constant. If $\Delta A$
denotes the coefficient change, then
\[
 \sum_{i<j,\ i+j=k}|\Delta A(i,j)|
 \le \left(\sum_i(1+z)^{-2}\right)^{1/2}
      \left(\sum_{i<j,\ i+j=k}(1+z)^2|\Delta A(i,j)|^2\right)^{1/2}
 \le C t^{1/4}\frac{t}{(B+t)^2}.
\]
Each $c_jc_i$ has norm at most one. Summing the squared row bounds
and splitting the sum at $t=B$ proves \eqref{eq:smooth}.

Fix $B$ so that the column norm error is below $\sqrt\gamma/2$.
By \eqref{eq:Fock} at $T$, equality of nullities and the min--max
principle for singular values, $\CD(\bar g)$ is bounded below by
$\sqrt\gamma/2$ on its kernel complement. Write $S=S(g_0-\bar g)$.
For a positive diagonal row rescaling $D_{\rm row}$,
\[
 \CD(g_0)=D_{\rm row}(I\otimes S)\CD(\bar g)S^{-1}.
\]
The change involves $O(B)$ orbitals, with weights of size $O(\log(2B))$.
Each orbital is occupied at most once, so $S$ and its inverse have
norms bounded in terms of $B$ alone. The same holds for the row
rescaling and its inverse by the bounds on the individual multipliers.
Since $\dist(S^{-1}v,K)\ge\dist(v,SK)/\norm S$ for every subspace $K$,
this gives a uniform singular-value bound for $\CD(g_0)$.
The retained row norms are at least $1/2$, so the compression of $H_Q$
to $\ran P_0$ has a uniform positive gap above its kernel.

\smallskip\noindent
\emph{Finite point potentials.}
Put $p=\sum_x\ip{\psi}{n_x\psi}$ over the pins, so that
$\norm{(I-P_0)\psi}^2\le p$. In each original row the part
$B^{\rm del}_{Q,\ell}$ consisting of deleted entries annihilates
$\ran P_0$, and the remaining part commutes with $P_0$. Hence
\begin{equation}\label{eq:finite}
 \sum_\ell\norm{B_{Q,\ell}P_0\psi}^2
 \le 2\ip{\psi}{H_Q\psi}
      +2\sum_\ell\norm{B^{\rm del}_{Q,\ell}\psi}^2
 \le 2\ip{\psi}{H_Q\psi}+C p .
\end{equation}
For the last inequality each deleted pair containing endpoint $i$
acts on $\psi$ with norm at most $\norm{c_i\psi}$, and each row
has at most two such terms. The sum of squared coefficients involving
a fixed orbital over all rows equals $2(2Q-1)/(Q+1)$. These sums are
the diagonal entries of the one-particle reduction of the pair
projector, a rotation-invariant operator of trace $2(2Q-1)$.
By positivity the kernel on the empty subspace is the common kernel
of $H_Q$ and the pins. For $\psi$ orthogonal to it, $P_0\psi$ remains
orthogonal. The compressed gap and \eqref{eq:finite} bound
$\norm{P_0\psi}^2$ by $C(\ip{\psi}{H_Q\psi}+p)$, proving the lemma.
\end{proof}

\section{The gap for separated pins}\label{sec:gap}

The pole calculation gives control at a single separation.
To propagate it we need a locality estimate before passing to the
degenerate zero space. We call a bound \emph{rapid in $s$} if it is
$\rapid{s}$ for every $M>0$. All constants below are independent of
$Q$ and of the locations of the pins.

\subsection{Locality in the lowest Landau level}

Let $f_{x,0}=f_x$ and let $f_{x,1}$ be the rotation of $e_1$ by a
rotation taking the north pole to $x$, up to phase. Put
$n_{x,j}=c(f_{x,j})^*c(f_{x,j})$. There is an exact formula
\begin{equation}\label{eq:coherent}
 H_Q=\frac{2Q-1}{A}\int n_{x,0}n_{x,1}\,\dd A_x .
\end{equation}
Indeed $f_{x,0}\wedge f_{x,1}$ runs through the coherent orbit of
the highest pair vector. Its projector integrated against $\dd A/A$
is the spin $Q-1$ projector divided by $2Q-1$, by invariance and trace.
Lifting to Fock space gives \eqref{eq:coherent}. We use this local
description as in \cite[Section 3]{Stability}.

For $i,j\in\{0,1\}$ we have
\begin{equation}\label{eq:overlap}
 |\ip{f_{x,i}}{f_{y,j}}|\le C e^{-c d(x,y)^2}.
\end{equation}
In fact with $u=\cos(d(x,y)/(2R))$ and $v=\sin(d(x,y)/(2R))$, the
absolute values of the four entries are $u^Q$,
$\sqrt Q\,v u^{Q-1}$ twice and
$|u^2-(Q-1)v^2|u^{Q-2}$, by expansion in the symmetric power.
This proves \eqref{eq:overlap} since $Q=2R^2$.

We also need derivatives along physical paths. For a path $x(s)$ with
speed $v_*$ and covariant acceleration of norm $a_*$,
\begin{equation}\label{eq:derivs}
 \norm{\dot n_x}\le C v_*,\qquad
 \norm{\ddot n_x}\le C(v_*^2+a_*).
\end{equation}
In a horizontal lift of the unit spinor, the derivative of $f_x$ is a
multiple of $f_{x,1}$ of magnitude $\sqrt Q\,v_* /(2R)$. Thus $\dot n_x$
is a sum of two bilinears in the fields at $x$. For the second derivative,
rotate the point to the chart origin. There
$|\dot z|=v_* /(2R)$ and $|\ddot z|=a_* /(2R)$ since the Christoffel
symbols vanish. In the local gauge with coefficients
$\binom Qj^{1/2}\bar z^j(1+|z|^2)^{-Q/2}$, the second derivative has only
indices $0,1,2$ and norm at most $C(Q|\dot z|^2+\sqrt Q|\ddot z|)$.
Apply $\norm{c(f)}=\norm f$ and the product rule.

\begin{lemma}\label{lem:local}
Let $\tau_t$ be Heisenberg evolution on Fock space for $H_Q$ with zero,
one or two fixed pins added. For even monomials $A_x,B_y$ of bounded
degree in the creation and annihilation fields of indices $0,1$ at the
indicated points,
\begin{equation}\label{eq:LR}
 \norm{[\tau_t(A_x),B_y]}\le C\min\{1,e^{v_0|t|-d(x,y)}\}.
\end{equation}
If $k$ has finite absolute time moments of all orders, including order
zero, the commutator of $\int_{\R}k(t)\tau_t(A_x)\,\dd t$ with $B_y$
is rapid in $d(x,y)$.
\end{lemma}
\begin{proof}
Let $G_x(t)$ be the maximum of the commutator norms with a single field
at $x$ in place of $A_x$. At $t=0$, evenness of $B_y$ and the canonical
anticommutation relations give the Gaussian bound \eqref{eq:overlap}
up to a constant. Commuting a field through an even product in
\eqref{eq:coherent} contracts it with one field and leaves a product of
three at the integration point. The contraction is bounded by
\eqref{eq:overlap}. A pin leaves a single field. Integrating the
Heisenberg equation, taking the commutator with $B_y$ and using the
product rule on the evolved fields gives, for $t\ge0$,
\[
 G_x(t)\le Ce^{-c d(x,y)^2}
   +C\int_0^t\int e^{-c d(x,z)^2}G_z(s)\,\dd\lambda(z)\,\dd s .
\]
Here $\lambda$ is area measure plus unit atoms at the pins. The integral
operator is uniformly bounded in the norm $\sup_x e^{d(x,y)}|G_x|$,
since $\int e^{-c d(x,z)^2+d(x,z)}\,\dd\lambda(z)$ is bounded by the
ball area estimate $|B_r(x)|\le\pi r^2$. Gr\"onwall's inequality, also
for reversed time, and the product rule give \eqref{eq:LR} together
with the trivial norm bound. Split the time integral at
$|t|=d(x,y)/(2v_0)$ to obtain the last assertion.
\end{proof}

\subsection{Counting small eigenvalues}

Let $P$ be the unpinned zero projection in the $N$-particle sector
and put $p_x=P n_x P$ on $\ran P$. Lemma~\ref{lem:poles} recovers the
occupation gap of \cite[Lemma 5.2]{Stability},
\[
 0\le p_x\le I,\qquad \spec(p_x)\subset\{0\}\cup[\eta,1]
\]
for some $\eta>0$, since the kernel is precisely that of $H_Q+n_x$.
Decrease $\eta$ to be at most the antipodal gap of the same lemma.

\begin{proposition}\label{prop:rank}
For all sufficiently large fixed $D$ and $L\ge D$, the spectral
projection of $S=p_a+p_b$ below $\eta/2$ has rank one.
\end{proposition}
\begin{proof}
Take $\widehat k(\omega)=\int k(t)e^{\ii t\omega}\,\dd t$ smooth,
supported inside $(-\gamma,\gamma)$ and equal to one at zero.
Use the unpinned evolution to form $D_a=\int k(t)\tau_t(n_a)\,\dd t$.
By \eqref{eq:Fock}, on this sector $PD_a=D_aP=P n_aP$.
Thus
\begin{equation}\label{eq:almost}
 [p_a,p_b]=P[D_a,n_b]P,\qquad \norm{[p_a,p_b]}=\rapid{L}
\end{equation}
by Lemma~\ref{lem:local}. The square root on $\spec(p_a)$ agrees with
a fixed smooth compactly supported function, using the gap at zero.
Fourier inversion and
$\norm{[e^{\ii t p_a},p_b]}\le |t|\norm{[p_a,p_b]}$ give the same
bound for $[\sqrt{p_a},p_b]$. In particular
\[
 p_ap_b+p_bp_a=2\sqrt{p_a}\,p_b\sqrt{p_a}+\rapid{L}
\]
in operator norm. Since $p_x^2\ge\eta p_x$, we get
$S^2\ge\eta S-C_M(1+L)^{-M}I$. For $D$ large this excludes the
entire interval $[\eta/4,3\eta/4]$ from the spectrum.

This inequality allows arbitrarily small positive eigenvalues. To count
the cluster, fix $a$ and move $b$ away from $a$ along a great circle
to the antipode $a^\perp$, always keeping separation at least $L$.
The spectral projection below $\eta/2$ is continuous, hence of constant
rank. At $a^\perp$, Lemmas~\ref{lem:kernel} and \ref{lem:poles}
restricted to $\ran P$ give rank one. Along the entire path
\eqref{eq:poly} supplies an exact zero, which exhausts the cluster.
\end{proof}

For $\psi$ orthogonal to \eqref{eq:poly}, so is $P\psi$. Consequently
\begin{align*}
 \norm{(I-P)\psi}^2&\le\gamma^{-1}\ip{\psi}{H_Q\psi},\\
 \tfrac{\eta}{2}\norm{P\psi}^2
 &\le\sum_{x=a,b}\norm{n_xP\psi}^2
 \le 2\sum_{x=a,b}\ip{\psi}{n_x\psi}+4\norm{(I-P)\psi}^2 .
\end{align*}
Adding the resulting bounds for the two components proves the first
part of Theorem~\ref{thm:main}.

\section{Local response and the two density profiles}\label{sec:density}

From now on $L\ge D$. The gap just proved lets us move a pin without
appreciably changing distant densities. Rotations then let us control
the density itself, even in regions far from both pins.

\begin{lemma}\label{lem:motion}
For a unit tangent derivative at $b$ with $a$ fixed,
\begin{equation}\label{eq:response}
 |\partial_b\rho_{a,b}(x)|\le C_M(1+d(x,b))^{-M}.
\end{equation}
The corresponding bound holds for motion of $a$.
\end{lemma}
\begin{proof}
Use a parallel normalized ground vector along the motion, and let
$\Res$ be the inverse of $H(a,b)$ on the ground-line complement,
extended by zero on the line. Differentiating the zero-energy equation
gives $\dot\Psi=-\Res\dot n_b\Psi$. We implement this derivative by a
filtered evolution, following quasi-adiabatic continuation
\cite{HW,BMNS}. Take a smooth imaginary odd multiplier equal to
$-\ii/\omega$ on $|\omega|\ge g$ and zero on $|\omega|\le g/2$.
Its inverse Fourier transform $k$ is real and has all absolute time
moments finite. Indeed the multiplier is in $L^2$, giving local
integrability of $k$ by Plancherel, and each positive-order derivative
is integrable, giving arbitrary power decay at infinity.

For the pinned evolution put $K=\int k(t)\tau_t(\dot n_b)\,\dd t$.
The spectral decomposition gives $K\Psi=-\ii\Res\dot n_b\Psi$ and
$\dot\Psi=-\ii K\Psi$. Although we constructed $\tau_t$ on Fock space,
$\dot n_b$ preserves particle number, so only the gap in the
$N$-electron sector enters. The derivative of the density is
$\ii(Q+1)\ip{\Psi}{[K,n_x]\Psi}/A$.
Apply \eqref{eq:derivs} and Lemma~\ref{lem:local} to the two bilinears
in $\dot n_b$.
\end{proof}

Write $s(x)=\min(d(x,a),d(x,b))$. Uniqueness and simultaneous rotation
of both pins and the observation point imply
\begin{equation}\label{eq:gradient}
 |\nabla_x\rho_{a,b}(x)|\le C_M(1+s(x))^{-M}.
\end{equation}
Indeed a rotation moving $x$ with any prescribed unit tangent velocity
can be chosen with angular speed $1/R$, so both pin speeds are at most
one. Apply Lemma~\ref{lem:motion} to their contributions.

\begin{lemma}\label{lem:bulk}
Let $c_Q$ be the density at the equator of an antipodal pair, independent
of the pair and equatorial point. Then for all allowed $a,b$,
\begin{equation}\label{eq:bulk}
 |\rho_{a,b}(x)-c_Q|\le C_M(1+s(x))^{-M}.
\end{equation}
\end{lemma}
\begin{proof}
Choose $y$ perpendicular to the two pin radii with $d(x,y)\le\pi R/2$.
Along the great circle perpendicular to $y$ move $b$ away from $a$
to $a^\perp$. This takes length at most $\pi R$ and stays at distance
$\pi R/2$ from $y$. By \eqref{eq:response},
$\rho_{a,b}(y)=c_Q+\rapid{R}$.

Now follow the shortest arc from $x$ to $y$. At arclength $u$ from
$x$, the distance to either pin $p$ is at least $u$ and at least
$\min(d(x,p),\pi R/2)$. To see both bounds put $\beta=d(x,y)/R$.
For $\beta>0$ the cosine of the angular distance to $p$ is
\[
 \frac{\sin(\beta-u/R)}{\sin\beta}\cos(d(x,p)/R).
\]
The prefactor belongs to $[0,1]$ and is at most $\cos(u/R)$ because
$\beta\le\pi/2$. Thus the distance to each pin is at least
$\max(u,s(x)/2)$. Integrating \eqref{eq:gradient} with exponent $M+1$
gives the result, including $x=y$ by the first estimate.
\end{proof}

Use the antipodal density to define a signed radial profile and its mass,
\begin{equation}\label{eq:mass}
 f_Q(s)=
 \begin{cases}
 c_Q-\rho_{a,a^\perp}(x),&s=d(x,a)\le\pi R/2,\\
 0,&s>\pi R/2,
 \end{cases}
 \qquad m_Q=\int f_Q(d(x,a))\,\dd A_x .
\end{equation}
By symmetry $f_Q$ is well defined and $A c_Q=N+2m_Q$ exactly.
Lemma~\ref{lem:bulk} and the bound $2\pi R\sin(s/R)\le 2\pi s$
on the length of a geodesic circle give uniform bounds on all fixed
absolute radial moments. In particular the mass outside radius $\ell$
is rapid in $\ell$, even with absolute values.

\begin{proposition}\label{prop:profiles}
Write $f_Q^\ell=f_Q\one_{[0,\ell]}$. Then
\begin{align}
 \rho_{a,b}(x)&=c_Q-f_Q^{L/3}(d(x,a))-f_Q^{L/3}(d(x,b))+E_{a,b}(x),
 \label{eq:profiles}\\
 |E_{a,b}(x)|&\le C_M(1+\max\{L,s(x)\})^{-M},
 \qquad \norm{E_{a,b}}_{L^1(\dd A)}=\rapid{L}.\label{eq:remainder}
\end{align}
\end{proposition}
\begin{proof}
When $d(x,a)\le L/3$, move $b$ away from $a$ to $a^\perp$. After
arclength $u$, the moving pin is $L+u$ from $a$ and at least
$2L/3+u$ from $x$. Integration of \eqref{eq:response} proves the
claim in this disk. Interchange the pins for the other disk.
Elsewhere $s(x)> L/3$ and \eqref{eq:bulk} applies.
Finally the region $s(x)\le t$ has area at most $2\pi t^2$.
Integrating the pointwise estimate on $s(x)\le L$ and on dyadic
annuli outside, with exponent $M+3$, proves the $L^1$ bound.
\end{proof}

\section{Determining the charge from the norm}\label{sec:charge}

The profile estimate is useful even before we know $m_Q$. We compute
the same derivative of the squared norm in two ways. Moving a zero in
the polynomial gives a Cauchy integral that detects the other deficit.
Rescaling all the variables gives a first spherical moment. Choosing the
two pin radii perpendicular makes the latter calculation insensitive to
the remote deficit.

\subsection{The remote deficit}

In \eqref{eq:poly} replace the pin spinors by $(1,a),(1,b)$ and
denote the resulting holomorphic section by $\Phi(a,b)$. Let
$Z(a,b)=\norm{\Phi(a,b)}^2$. Rotation invariance of the norm with
\emph{unit} pin spinors gives
\begin{equation}\label{eq:norm}
 \log Z=N\log\big((1+|a|^2)(1+|b|^2)\big)+F_Q(t),\qquad
 t=\frac{|a-b|^2}{(1+|a|^2)(1+|b|^2)}=\sin^2\frac L{2R}.
\end{equation}
Indeed each pin spinor occurs with degree $N$, and pairs with a fixed
$t$ form one rotation orbit. The function $F_Q$ is smooth on $(0,1)$.

\begin{lemma}\label{lem:cauchy}
Uniformly for $D\le L\le\pi R/2$,
\begin{equation}\label{eq:cauchy}
 t F_Q'(t)=-m_Q+\rapid{L}.
\end{equation}
\end{lemma}
\begin{proof}
Evaluate at $a=0$, $b=w=\tan(L/(2R))>0$. Since $t$ is rotation
invariant this suffices. The Wirtinger derivative in $a$ yields
\begin{equation}\label{eq:integral}
 -\frac{t}{w}F_Q'(t)
 =\left.\partial_a\log Z(a,w)\right|_{a=0}
 =-\int\frac{\rho_{0,w}(x)}{z(x)}\,\dd A_x .
\end{equation}
For the last equality use the product resolution of the identity on the
electron variables. Each derivative of a factor $z_i-a$ contributes
$-1/(z_i-a)$, whose sum has expectation given by the one-body density.
The kernel is locally integrable, and the factor being differentiated
also vanishes at the apparent pole.

Insert \eqref{eq:profiles}. The constant and the profile at zero integrate
to zero by rotation. The mean of $1/z$ on each geodesic circle about
$w$ of radius at most $L/3$ is $1/w$. Indeed in a rotated complex chart
centered at $w$ the circle is Euclidean, with uniform angular measure,
and the function is holomorphic on the disk since its sole pole lies
outside. Thus the second profile contributes
$(m_Q+\rapid{L})/w$ to the right of \eqref{eq:integral}.

It remains to estimate the remainder after multiplying by $w$.
For $s=d(x,0)$ we have $|1/z|=\cot(s/(2R))\le 2R/s$ and
$w\le C L/R$. On $s\le L$ the integral of $w/|z|$ is at most $CL^2$,
so we use the supremum bound in \eqref{eq:remainder}. On $s>L$ the
kernel is bounded after multiplication by $w$, and the $L^1$ estimate
applies. Both contributions are rapid in $L$.
\end{proof}

\subsection{A dilation at right angles}

\begin{proposition}\label{prop:mass}
The mass in \eqref{eq:mass} satisfies $m_Q=1/3+O(Q^{-1})$.
\end{proposition}
\begin{proof}
Take the pins at $0,1$, so $L=\pi R/2$. Put
$\zeta(x)=\cos(d(x,0)/R)=(1-|z|^2)/(1+|z|^2)$.
We claim the exact identity
\begin{equation}\label{eq:dilation}
 \left.\frac{\dd}{\dd s}\log Z(0,e^s)\right|_{s=0}
 =2N+(Q+2)\int \zeta(x)\rho_{0,1}(x)\,\dd A_x .
\end{equation}
Up to a constant independent of the pins, the norm integral on $\C^N$
has the squared absolute value of the polynomial
\[
 \prod_{i<j}(z_j-z_i)^3\prod_i(z_i-a)(z_i-b)
\]
against $\prod_i(1+|z_i|^2)^{-Q-2}\dd^2 z_i$. Here $Q$ comes from the
unit electron spinors and $2$ from the area element. Substitute
$z_i=e^s z_i'$ as the pins scale. The total degree with the pins included
is $3N(N-1)/2+2N=N(Q+2)/2$. Thus the square contributes $N(Q+2)$
to the log derivative and the Jacobian gives $2N$. The weights contribute
$-(Q+2)\int(1-\zeta)\rho_{0,1}\,\dd A$, proving \eqref{eq:dilation}.
At fixed $N$ the log derivatives of the transformed weights are bounded,
justifying differentiation under the integral.

On the left of \eqref{eq:dilation}, $t=e^{2s}/(1+e^{2s})$ has
$t'(0)=t(0)=1/2$. Equations \eqref{eq:norm} and \eqref{eq:cauchy}
therefore give $N-m_Q+\rapid{R}$. On the right, the constant background
has zero vertical moment. The radial profile centered at $1$ has zero
vertical moment as well, by reflection in the equator. For the profile
at zero the difference between its vertical moment and its mass is
$O(R^{-2})$, using $1-\cos(u/R)\le u^2/(2R^2)$ and the uniform absolute
second moment. Truncation and the error in \eqref{eq:profiles} contribute
rapid errors in $R$. Hence
\[
 \int\zeta\rho_{0,1}\,\dd A=-m_Q+O(Q^{-1}),\qquad
 N-m_Q=2N-(Q+2)m_Q+O(1).
\]
It follows that $(Q+1)m_Q=N+O(1)$, and $Q+1=3N$.
\end{proof}

Since $Ac_Q=N+2m_Q$, we have $c_Q=1/(6\pi)+O(Q^{-1})$.
In a disk of radius $r\le L/3$ about one pin, the other truncated
profile vanishes, the missing tail of the first is rapid in $r$, and
the integrated remainder is rapid in $L$. The difference of backgrounds
costs $O(r^2/Q)$ by the disk area bound. This proves \eqref{eq:charge}.
The inequalities apply to the signed density difference, without a
monotonicity assumption on its profile.

\section{Exchange and time evolution}\label{sec:phase}

\subsection{The physical connection}

The unit section $\Psi=\Phi(a,b)/\sqrt{Z(a,b)}$ returns to itself under
an unordered exchange within the chart. Its symmetry fixes the phase
for a single exchange directly, avoiding a choice of square root of
a winding phase. Holomorphic dependence of $\Phi$ gives
\[
 \A=\ii\ip{\Psi}{\dd\Psi}
     =\frac{\ii}{2}(\partial-\bar\partial)\log Z,\qquad
 \omega=-\im\left(\frac{\bar a\,\dd a}{1+|a|^2}
                 +\frac{\bar b\,\dd b}{1+|b|^2}\right).
\]
The form $\omega$ is $(\ii/2)(\partial-\bar\partial)$ applied to
$\log((1+|a|^2)(1+|b|^2))$. The same operator applied to $\log|a-b|^2$
gives $-\dd\arg(a-b)$. Thus \eqref{eq:norm} and \eqref{eq:cauchy} yield
for $D\le L\le \pi R/2$,
\begin{equation}\label{eq:connection}
 \A=N\omega+(m_Q+\epsilon_Q(t))\big(\dd\arg(a-b)+\omega\big),
 \qquad |\epsilon_Q(t)|\le C_M(1+L)^{-M}.
\end{equation}
For a single coordinate $z=x+\ii y$, the exterior derivative of its
term in $Q\omega$ is $-2Q(1+|z|^2)^{-2}\dd x\wedge\dd y$, minus
the physical area form. Consequently the electromagnetic phase for
the two paths combined is $(Q/3)\int\omega$. In these units one flux
quantum occupies area $2\pi$.

For \eqref{eq:exchange}, $\int\dd\arg(a-b)=\pi$ and
$\int\omega=-2\pi h^2/(1+h^2)$. Since $N-Q/3=1/3$,
Proposition~\ref{prop:mass} gives
\[
 \int\left(\A-\frac Q3\omega\right)
 =\frac{\pi}{3}+\frac23\int\omega+O(Q^{-1})+\rapid{L}.
\]
This proves \eqref{eq:phase}. In terms of the solid angle
$\Omega=4\pi h^2/(1+h^2)$, the correction is $-\Omega/3$, consistent
with the single-hole curvature term of \cite{ESGA} and the transport
formula of \cite[Appendix E]{CLW}. Reversing the path reverses all
these phases.

More generally, consider piecewise smooth paths closing as an unordered
pair, of combined length at most $C L_*$ where $L_*$ is the minimum
separation. Assume $L_*\to\infty$ and the paths lie in a disk of radius
$C L_*=o(R)$, rotated to the chart origin. If the continuous argument of
$a-b$ changes by $k\pi$, then
\begin{equation}\label{eq:braid}
 \gamma-\frac Q3\int\omega
 =\frac{k\pi}{3}+O\left(\frac{1+L_*^2}{Q}\right)
      +\rapid{L_*}\pmod{2\pi}.
\end{equation}
Indeed the metric $2R|\dd z|/(1+|z|^2)$ gives
$\int|\omega|=O(L_*^2/Q)$, and $|a-b|\ge c L_*/R$ by \eqref{eq:norm}.
Hence $\int|\dd\arg(a-b)|=O(1)$ and we can integrate
\eqref{eq:connection} with the stated errors. A simple positive
exchange has $k=1$ and one positive encircling has $k=2$.

\subsection{An adiabatic error bound}

Parameterize \eqref{eq:exchange} by $\theta=\pi s$, $0\le s\le1$.
The Euclidean radius of each circle of latitude is
$R\sin(L/(2R))\le L/2$, so speeds and ambient accelerations are
$O(L)$. Equation \eqref{eq:derivs} implies
$\norm{\dot H}\le C(1+L)$ and $\norm{\ddot H}\le C(1+L)^2$,
where dots now refer to $s$. Choose the parallel unit ground vector
$\psi(s)$ starting at $\Psi_0$, put $\Pi=|\psi\rangle\langle\psi|$
and again write $\Res$ for the reduced inverse. Then
\[
 \dot\psi=-\Res\dot H\psi,\qquad \Res=(H+\Pi)^{-1}-\Pi.
\]
The gap bounds $\norm{\Res}$ uniformly. The first formula bounds
$\norm{\dot\psi}$ by $C(1+L)$ and differentiating the second gives
the same bound for $\norm{\dot\Res}$. Another derivative of the first
gives $\norm{\ddot\psi}\le C(1+L)^2$.

For evolution $\ii\dot\psi_{\rm act}/\mathcal T=H\psi_{\rm act}$ use
the approximate solution $\chi=\psi+(\ii/\mathcal T)\Res\dot\psi$.
Since $H\Res\dot\psi=\dot\psi$,
\[
 \frac{\ii}{\mathcal T}\dot\chi-H\chi
 =-\frac1{\mathcal T^2}\frac{\dd}{\dd s}(\Res\dot\psi).
\]
Integrating by unitarity and including the endpoint corrections yields
$\norm{\psi_{\rm act}(1)-\psi(1)}\le C(1+L)^2/\mathcal T$.
Finally $\psi(1)=\exp(\ii\int\A)\Psi_0$ by the parallel condition
and the returning section. The ground energy vanishes identically.
This completes the proof of Theorem~\ref{thm:main}.


\small
\begin{thebibliography}{99}
\setlength{\itemsep}{3pt}
\bibitem{ASW}
D. Arovas, J. R. Schrieffer and F. Wilczek,
\href{https://doi.org/10.1103/PhysRevLett.53.722}{Fractional statistics and the quantum Hall effect},
\emph{Phys. Rev. Lett.} \textbf{53} (1984), 722--723.

\bibitem{BMNS}
S. Bachmann, S. Michalakis, B. Nachtergaele and R. Sims,
Automorphic equivalence within gapped phases of quantum lattice systems,
\emph{Commun. Math. Phys.} \textbf{309} (2012), 835--871.
\arx{1102.0842}.

\bibitem{CLW}
T. Can, M. Laskin and P. Wiegmann,
Geometry of quantum Hall states: Gravitational anomaly and transport coefficients,
\emph{Ann. Phys.} \textbf{362} (2015), 752--794.
\arx{1411.3105}.

\bibitem{DK}
F. Dupont and S. Klevtsov, Chern classes of Laughlin bundles on the
quasihole moduli space, \arx{2605.18089} (2026).

\bibitem{ESGA}
T. Einarsson, S. L. Sondhi, S. M. Girvin and D. P. Arovas,
Fractional spin for quantum Hall effect quasiparticles,
\emph{Nucl. Phys. B} \textbf{441} (1995), 515--529.
\arx{cond-mat/9411078}.

\bibitem{Eum}
K. Eum, Moore--Read construction and explicit monodromies of Laughlin
states on Riemann surfaces, \arx{2608.19619} (2026).

\bibitem{Gao}
Q. Gao, Improving the lower bound on the Laughlin gap: An SDP search,
\arx{2610.12700} (2026).

\bibitem{Goel}
D. Goel,
\href{https://doi.org/10.5281/zenodo.25250139}{Laughlin's (1983) one-third fractional quantum Hall phase holds in disordered continua},
Zenodo, v1.16 (2026).

\bibitem{Haldane}
F. D. M. Haldane,
\href{https://doi.org/10.1103/PhysRevLett.51.605}{Fractional quantization of the Hall effect: A hierarchy of incompressible quantum fluid states},
\emph{Phys. Rev. Lett.} \textbf{51} (1983), 605--608.

\bibitem{HW}
M. B. Hastings and X.-G. Wen, Quasiadiabatic continuation of quantum
states: The stability of topological ground-state degeneracy and emergent
gauge invariance, \emph{Phys. Rev. B} \textbf{72} (2005), 045141.
\arx{cond-mat/0503554}.

\bibitem{LLR}
G. Lambert, D. Lundholm and N. Rougerie, Quantum statistics transmutation
via magnetic flux attachment, \arx{2201.03518} (2022).

\bibitem{Laughlin}
R. B. Laughlin,
\href{https://doi.org/10.1103/PhysRevLett.50.1395}{Anomalous quantum Hall effect: An incompressible quantum fluid with fractionally charged excitations},
\emph{Phys. Rev. Lett.} \textbf{50} (1983), 1395--1398.

\bibitem{LR}
D. Lundholm and N. Rougerie, Emergence of fractional statistics for tracer
particles in a Laughlin liquid, \emph{Phys. Rev. Lett.} \textbf{116}
(2016), 170401. \arx{1601.02508}.

\bibitem{Gap}
OpenAI,
\href{https://github.com/openai/math/tree/main/preprints/A-Fock-space-inequality-and-the-Laughlin-spectral-gap-September-24-2026}{A Fock-space inequality and the Laughlin spectral gap},
OpenAI Math Release, September 24, 2026.

\bibitem{Stability}
OpenAI,
\href{https://github.com/openai/math/tree/main/preprints/Uniform-Stability-of-the-Spherical-Laughlin-Gap-October-5-2026}{Uniform stability of the spherical Laughlin gap},
OpenAI Math Release, October 5, 2026.

\bibitem{SK}
M. G. Scheer and E. Khalaf, A hierarchy of exact lower bounds on the
Laughlin spectral gap, \arx{2610.18854} (2026).

\bibitem{TWY}
H. Q. Trung, Y. Wang and B. Yang, Spin-statistics relation and Abelian
braiding phase for anyons in the fractional quantum Hall effect,
\emph{Phys. Rev. B} \textbf{107} (2023), L201301.
\arx{2208.13786}.
\href{https://doi.org/10.1103/PhysRevB.108.199901}{Erratum},
\emph{Phys. Rev. B} \textbf{108} (2023), 199901.

\bibitem{Zhao}
K. Zhao et al., Hidden coherence and controlled quasihole motion in a
fermionic Laughlin state on a superconducting quantum processor,
\arx{2611.10687} (2026).
\end{thebibliography}
\end{document}